\documentclass[11pt,a4paper]{article}
\usepackage[left=21mm,right=21mm,top=19mm,bottom=19mm,footskip=25pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,needspace}
\usepackage[hidelinks,bookmarksopen=true,bookmarksopenlevel=1,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={A proof of the Faudree--Lehel conjecture},pdfauthor={Kecai Deng},pdfkeywords={irregularity strength, edge weighting, minimum degree}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{plain}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\allowdisplaybreaks[2]
\newcommand{\papertitle}{A proof of the Faudree--Lehel conjecture}
\title{A proof of the Faudree--Lehel conjecture}
\author{Kecai Deng}
\date{}
\begin{document}
\vspace*{26pt}
{\centering
{\LARGE\papertitle\par}
\vspace{16pt}
{\large Kecai Deng\par}
\vspace{5pt}
{\small School of Mathematical Sciences, Huaqiao University, Quanzhou 362000, Fujian, PR China\par}
\vspace{3pt}
{\small\ttfamily\href{mailto:kecaideng@126.com}{kecaideng@126.com}\par}}
\vspace{10pt}
\begin{abstract}
The irregularity strength $s(G)$ of a graph $G$ is the least positive integer $k$
for which the edges can be assigned weights in $\{1,\ldots,k\}$ so that all
weighted degrees are distinct. We prove that $s(G)\le n/\delta+C$ for every
simple graph of order $n$ and minimum degree $\delta\ge1$ with no isolated
edge, where $C$ is an absolute constant. This confirms the generalized
Faudree--Lehel conjecture and, in particular, the original conjecture for
regular graphs. A key step is a fourth moment estimate for cumulative degree
counts in a random spanning subgraph. It requires no bound on the maximum
degree of $G$.
\end{abstract}

\section{Introduction}
All graphs are finite, simple and undirected unless otherwise stated.
Let $G=(V,E)$ be a graph of order $n$ and minimum degree $\delta$.
For an edge weighting $w:E\to\mathbb R$, the weighted degree of $v$ is
$\sigma_w(v)=\sum_{e\ni v}w(e)$. We call $w$ \emph{irregular} if the
weighted degrees are pairwise distinct, even for vertices in different components.
The \emph{irregularity strength} $s(G)$, introduced by Chartrand et al.~\cite{Char},
is the least positive integer $k$ for which $G$ admits an irregular weighting
with weights in $\{1,\ldots,k\}$. We assume that $\delta\ge1$ and that
$G$ has no isolated edge, that is, no component isomorphic to $K_2$.

If $G$ is $d$-regular with $d\ge2$, edge weights in $\{1,\ldots,k\}$ give
at most $d(k-1)+1$ distinct weighted degrees. Hence
$s(G)\ge1+\lceil(n-1)/d\rceil$. Faudree and Lehel~\cite{FL} conjectured
in 1987 that $s(G)\le n/d+C$ for some absolute constant $C$.

For general graphs, Kalkowski, Karo\'nski and Pfender~\cite{KKP}
proved that $s(G)\le6\lceil n/\delta\rceil$. Przyby{\l}o and Wei~\cite{PW}
improved this to $s(G)\le n/\delta+O_\varepsilon(1+n/\delta^{1+\varepsilon})$
for each fixed $0<\varepsilon<1/4$. We prove the generalized
Faudree--Lehel conjecture stated in~\cite{PW}.

\begin{theorem}\label{thm:main}
There is an absolute constant $C$ such that every simple graph $G$ of order $n$ and minimum degree
$\delta\ge1$ with no isolated edge satisfies
\[
                          s(G)\le \frac n\delta+C .
\]
\end{theorem}

Taking $G$ to be $d$-regular gives the original conjecture.

\begin{corollary}[Faudree--Lehel conjecture, 1987]\label{cor:FL}
There is an absolute constant $C$ such that every simple $d$-regular
graph $G$ of order $n$ with $d\ge2$ satisfies
\[
 s(G)\le \frac nd+C.
\]
\end{corollary}

If only adjacent vertices need to be distinguished, the weights $1,2,3$
suffice. This is the
1-2-3 conjecture of Karo\'nski, {\L}uczak and \mbox{Thomason}~\cite{KLT},
proved by Keusch~\cite{Keusch}. With just two weights, $1$ and $2$, the
weighted degree of a vertex $v$ in a $d$-regular graph is $d+d_H(v)$,
where $H$ is the spanning subgraph formed by the edges of weight~$2$.
Alon and Wei~\cite{AW} conjectured that $H$ can be chosen with a nearly
uniform degree distribution. Ma and Xie~\cite{MX} proposed a related
conjecture for regular multigraphs and showed that it implies the
Faudree--Lehel conjecture.

\Needspace{7\baselineskip}
\paragraph*{Outline of the proof.}
Write $d=\delta$, $d_v=d_G(v)$ and $x=n/d$.
Two difficulties already arise for $K_{d,m}$ with $m\gg d$.
In the random subgraph of Frieze et al.~\cite{FG}, each vertex receives
an independent uniform variable on $[0,1]$, and an edge is retained
if the variables at its ends sum to more than one. Changing one variable
in the smaller part can change all $m$ degrees in the larger part.
Moreover, even a maximum matching covers only $2d$ vertices.

To limit the effect of a single variable, we use the same $U_v$ on at
most $2d-1$ incidences at $v$ and separate variables on the rest.
Interchanging $U_v$ with a threshold gives a fourth moment bound for
cumulative degree counts (Section~\ref{sec:rank}). The set of vertices
counted may itself be random. In Section~\ref{sec:pairs}, for instance,
choices at the center of a star may determine both whether we count a
leaf and how much we shift its degree.

Suppose $s(G)-x\to\infty$ along a sequence of graphs. In Section~\ref{sec:excess}
we minimize a quadratic function to prescribe some weighted degrees and
exchange two coordinates to separate the others. Together with
Lemma~\ref{lem:rank} this gives, with an absolute implied constant,
\[
 s(G)\le\sum_v\frac1{\min(d_v,2d)}+O(1+n/d^2).
\]
If $d\to\infty$, it follows that $d=o(x)$ and $\sum_v\min(d_v-d,d)=O(n)$.

In this case take an edge-minimal spanning subgraph $P$ of minimum degree
at least $d$ (Section~\ref{sec:table}). If at least $nd/2000$ edges of $P$
have both ends of $P$-degree less than $3d$, we arrange the residues of
the scaled sums in a grid with $d$ rows (Sections~\ref{sec:many} and~\ref{sec:pairs}).
Here we use a minimal edge cover in place of a matching. Its components
are stars. Moving the center of a two-edge star from row $i-1$ to row $i$ while keeping its leaves in
their rows changes just one cumulative count, the total in rows $0,\ldots,i-1$.
Lemma~\ref{lem:rank} bounds the discrepancies in these counts. We use integral
flows and cycle covers to assign columns to single-edge stars. Bounded
corrections on a spanning forest separate equal sums.

If there are fewer than $nd/2000$ such edges, most edges of $P$ meet
vertices of $P$-degree at least $3d$. We use these edges to fill an
interval from both ends (Section~\ref{sec:few}).

If $d$ does not tend to infinity, fix it on a subsequence and set aside
the $d$-regular components. Let $n$ be the remaining order and suppose
$n\to\infty$. If only $o(n)$ vertices have degree greater than $d$, we
again use one of these constructions. Otherwise, on a subsequence, we
can leave a fixed fraction of each cell unused (Section~\ref{sec:slack}).
We divide each spanning tree in preorder into blocks of three to five
vertices. The changes in weighted degrees have signed sum zero on each
block. Since each subtree is an interval, at most two blocks contribute
to the correction on any tree edge.

Section~\ref{sec:regular} treats the regular components and completes the
proof. We give no numerical value for $C$. Section~\ref{sec:sharp} contains
sharp bounds for several classes of graphs and three conjectures.

\section{Cumulative degree counts}\label{sec:rank}
Fox, Luo and Pham~\cite{FLP} and Hou, Hu and Wang~\cite{HHW} studied the
number of vertices of a given degree in the random subgraph of Frieze
et al.~\cite{FG}. For estimates on intervals of degrees see Montgomery, Pokrovskiy
and Sudakov~\cite[Lemma~3.1]{MPS}.

We use $\ind_{\mathcal A}$ for the indicator of an event $\mathcal A$
and $z_+=\max(z,0)$.

\begin{lemma}\label{lem:rank}
Let $J$ be a simple graph. At each vertex $v$ designate some incidences
as \emph{primary} and the others as \emph{extra}. Use one random variable
$U_v$ for all primary incidences at $v$, and a separate variable for
each extra incidence. All these variables are independent and uniform
on $[0,1]$. Put an edge in $J'$ if the two variables on it have sum
greater than one. All designations are made in advance.

Write $m_v-1$ for the number of primary incidences at $v$.
Let $n,d$ be positive integers, put $x=n/d$, and suppose $m_v\le2d$ for all $v$.
Fix a set $A$ of at most $n$ vertices and an integer $M$ such that
$d/2\le m_v\le M\le2d$ for $v\in A$. For $B\subseteq A$ and integer
shifts $t_v$, put
\[
 R_v=(d_{J'}(v)+t_v)\bmod M,\qquad
 Z_I=\sum_{v\in B}\left(\ind_{\{R_v\in I\}}-\frac{|I|}{m_v}\right).
\]
For each $v\in A$, membership in $B$ and the shift $t_v$ may depend
on a fixed set of variables unused on the edges incident with $v$. Each variable
may occur in these sets for at most $b_0$ vertices, and each $t_v$ has at
most $b_0$ possible values, where $b_0$ is a constant.

Fix a set $W$ of $h$ consecutive residues modulo $M$, $1\le h\le M$.
For cyclic intervals $I\subseteq W$, we have
\[
             \E\max_I (Z_I)_+^4=O(xh+(xh)^2).
\]
If $m_v=M$ on $A$, the same bound holds with $|Z_I|$ in place of
$(Z_I)_+$. The implicit constants depend only on $b_0$.
\end{lemma}

\begin{proof}
For a primary incidence at $v$, call one minus the variable at the other end
its \emph{threshold}.
By simplicity the thresholds at $v$ are independent uniform variables.
They and $U_v$ are independent of the number of selected extra incidences
at $v$. Thus the number of selected primary incidences is the rank of
$U_v$ among these thresholds, counted from zero. It is uniform on
$\{0,\ldots,m_v-1\}$ even given the extra count.

At $v$ either do nothing or fix a primary incidence and interchange
$U_v$ with its threshold $1-Y$ by $(U_v,Y)\mapsto(1-Y,1-U_v)$. These $m_v$
measure-preserving involutions $T$ leave the extra count, membership
and shift at $v$ unchanged, and run through all ranks almost surely.

For later use, if $|S|\le4$, $S\subseteq A$, then for arbitrary
sets of residues $I_v$,
\begin{equation}\label{eq:joint}
 \Prb(R_v\in I_v\ \forall v\in S)=O\left(\prod_{v\in S}\frac{|I_v|}{d}\right).
\end{equation}
It suffices to use deterministic shifts and take the union over their
boundedly many possible tuples, without conditioning on them. At $v\in S$
average over the identity and the interchanges using thresholds
outside $S$. For $a=|S|$ there are at least
$\max(1,m_v-a+1)\ge m_v/a$ choices. At most $|I_v|$ succeed at $v$
since the ranks are distinct modulo $M$. At each other vertex of $S$ at most two edges can be affected.
Thus we can delete $v$ at cost $O(|I_v|/d)$ while enlarging each
remaining set by cyclic distance two, at most a factor five.
Induction proves the claim.

Fix $I$, put $\mu=x|I|$, $X_v=\ind_{\{v\in B,\,R_v\in I\}}$,
$N=\sum_{v\in A}X_v$, and write $Z=(Z_I)_+$ or $Z=Z_I$ in the
two cases. A bar denotes averaging over the $m_v$ choices at $v$.
Since $\overline{X_v\circ T}\le\ind_{\{v\in B\}}|I|/m_v$,
we have $Z_I\le\sum_v(X_v-\overline{X_v\circ T})$, with equality
in the signed case. Multiply by $Z^3$, which is nonnegative in the
other case. Since $Z_I Z^3=Z^4$, a change of variables gives
\[
 \E Z^4\le\sum_v\overline{\E X_v\big(Z^3-(Z\circ T)^3\big)}.
\]
Put $D_T=|Z-Z\circ T|$. We claim that $\E X_vD_T^3=O(|I|/d)$.
For fixed $T$, the two vertices carrying the swapped variables and at most
$2b_0$ others whose rules can change contribute $O(1)$. The remaining
vertices that can be affected form a fixed set of size $O(d)$, since
each variable is used on at most $2d-1$ incidences. Only vertices whose residues
are within cyclic distance two of an endpoint of $I$ can contribute.
In the cube, terms with $j$ distinct such vertices have $O(d^j)$
choices and expectation after multiplication by $X_v$ at most
$O(|I|/d^{j+1})$ by \eqref{eq:joint}.

Let $u=\|Z\|_4$. The cubic difference is $O(|Z|^2D_T+D_T^3)$.
H\"older's inequality with weights $X_v$ and $N\le |Z|+2\mu$ give
\[
 u^4=O\big(\mu^{1/3}(\E N|Z|^3)^{2/3}+\mu\big)
     =O\big(\mu^{1/3}u^{8/3}+\mu u^2+\mu\big).
\]
Absorbing the first two terms gives $u^4=O(\mu+\mu^2)$.

Put $H=xh$. Every subinterval of a block $I'$ has absolute error
at most $(Z_{I'})_++2x|I'|$ by counting. This suffices for $H<1$.
Otherwise bisect $W$ as evenly as possible down to level
$r=\lceil\log_2\min(h,H)\rceil$. At level $i$ there are at most $2^i$
blocks of length at most $3h/2^i$. Hence the largest error
(positive part or absolute value) has fourth moment
$O(H+H^2 2^{-i})=O(H^2 2^{-i})$. An interval uses at most four maximal
whole blocks per level, allowing wraparound, and at most two partial
last blocks. For $x\ge1$ the last blocks are singletons. For $x<1$
each has $x|I'|\le x\lceil h/2^r\rceil\le1+x$. Thus by subadditivity
and Minkowski's inequality the maximal error has $L^4$ norm
$O(1+\sqrt H\sum_{i\ge0}2^{-i/4})=O(\sqrt H)$.
\end{proof}

For example, take all incidences primary, $M=d=D=\Delta(J)+1\ge2$,
and $A=B$ any $m=n\ge1$ vertices of maximum degree, with zero shifts.
Then $\E\max_{0\le k\le D}|Z_{[0,k)}|=\Theta(\sqrt m)$.
Indeed, taking $h=D$ in Lemma~\ref{lem:rank} gives the upper bound
since $xh=m$. For the lower bound let $k=\lfloor D/2\rfloor$ and
$Y=Z_{[0,k)}$. The indicators have mean $k/D\in[1/3,1/2]$ and are
decreasing in independent variables. Thus Harris's inequality gives
$\E Y^2\ge2m/9$, and H\"older's inequality gives
$\|Y\|_2^3\le\|Y\|_1\|Y\|_4^2=O(m)\|Y\|_1$. Hence $\E|Y|=\Omega(\sqrt m)$.

\Needspace{10\baselineskip}
\section{Prescribing and separating weighted degrees}\label{sec:excess}
We use a variant of the rounding lemma of Alon and Wei~\cite[Lemma~4.1]{AW}
that also preserves certain integral weighted degrees.

\begin{lemma}\label{lem:round}
Let $w$ be a real edge weighting of a simple graph $G$, and let
$B\subseteq V(G)$ induce a bipartite graph. Each $w(e)$ can be rounded
to its floor or ceiling so that the new weighting $w'$ satisfies
$-1<\sigma_{w'}(v)-\sigma_w(v)\le1$ at every vertex $v$ and preserves
$\sigma_w(v)$ whenever $v\in B$ and $\sigma_w(v)$ is an integer.
\end{lemma}
\begin{proof}
Constrain each weight and sum between its original floor and ceiling.
At an extreme point the $f$ columns of the unsigned incidence matrix
for fractional weights are independent on the $t$ tight rows meeting them,
or a two-sided perturbation is possible. Hence $f\le t$. Each tight
row meeting a fractional edge meets at least two, since its sum is integral.
Thus $2t\le2f$, and equality leaves disjoint cycles of fractional edges.
An even cycle would give a dependence by alternating signs. On each odd
cycle consecutive fractional parts sum to one, so all are $1/2$.
Since $G[B]$ is bipartite, each such cycle has a vertex outside $B$.
Round alternately around the cycle starting at this vertex. The two
choices change its sum by $+1$ or $-1$ and preserve all other sums.
If its original sum was fractional, move to the other permitted endpoint.
Otherwise increase the sum by one.
\end{proof}

On a graph $T$ with current sums $c$ (including fixed offsets), prescribe
sums $b$ on $B=V(T)\setminus S$, where $S$ meets every component.
To separate the sums on $S_0\subseteq S$, set $b|_S=0$ and fix $\tau>0$. Following the idea of
Bang's lemma~\cite[Lemma~3]{Ball}, permute $0,\tau,\ldots,(|S_0|-1)\tau$
on $S_0$ as coordinates of $h$, setting $h=0$ on $S\setminus S_0$.
Choose the permutation maximizing
\[
 \min_{h_B}\Phi(h),\qquad
 \Phi(h)=(c-b)^{\mathsf T}h+\tfrac12\sum_{uv\in E(T)}(h_u+h_v)^2 .
\]
The quadratic part is positive definite on vectors vanishing on $S$,
since opposite entries along every edge would force all entries zero.
At the minimizer $h$, add $h_u+h_v$ to the weight of $uv$. The new sums $\sigma$ satisfy
$\sigma-b=\nabla\Phi(h)$, zero on $B$.

For $i,j\in S_0$, $a=h_i-h_j>0$, swap these entries and minimize again,
obtaining $h-ar$. Thus $r|_S=e_i-e_j$ and
$r_v=-\sum_{u\in N_T(v)}r_u/d_T(v)$ for $v\in B$. Expanding $\Phi(h-ar)\le\Phi(h)$ yields
\begin{equation}\label{eq:exchange}
 \sigma_i-\sigma_j\ge \tfrac a2\sum_{uv\in E(T)}(r_u+r_v)^2 .
\end{equation}
With $B=\varnothing$, if vertices of $S_0$ have degree at least $d$
and none lies on an isolated edge, this energy is
$d_T(i)+d_T(j)-2\ind_{\{ij\in E(T)\}}\ge d$.
Taking $\tau=4/d$ gives gaps at least two, surviving
Lemma~\ref{lem:round} applied to the additions. Hence integer additions
in $[0,\lceil8|S_0|/d\rceil]$ suffice.

\begin{lemma}\label{lem:dense}
Let $G$ be a simple graph of order $n$ and minimum degree $d\ge1$
with no isolated edge. Write $d_v=d_G(v)$. Then
\[
 s(G)\le\sum_{v\in V(G)}\frac{1}{\min(d_v,2d)}+O(1+n/d^2),
\]
where the implied constant is absolute.
\end{lemma}
\begin{proof}
Put $x=n/d$. We shall choose a set $S$ whose weighted degrees are distinct
multiples of a prime $q$ and prescribe distinct nonmultiples on its complement.
Fix a large constant $t$. We may assume $d,x\ge100t^3$, since the preceding
bound gives $s(G)\le1+\lceil8x\rceil$. Put
$k=\lceil t^2(1+d/x)\rceil\le d/10$ and choose a prime
$d/(2tk)\le q\le d/(tk)$ by Bertrand's postulate.
Since $t^2\max(1,d/x)\le k\le3d/(100t)$, we have $5\le q\le\min(d,x)/t^3$.

\emph{Adjustable edges.}
Maximize $\sum_{v\notin S}\min(k,\rho_v)-d|S|/3$ over $S$,
where $\rho_v=|N(v)\cap S|$. Comparing with the empty set gives
$|S|\le3xk$. Split $B=V\setminus S$ into $P=\{v\in B:\rho_v<k\}$
and $Q=B\setminus P$. Adding a vertex of $B$ shows it has at most
$d/3+k$ neighbors in $P$. Deleting one of $S$ shows it has at least
$d/3$ neighbors in $B$ with $\rho_v\le k$.

Reserve in $T$ any $\min(k,\rho_v)$ edges from each $v\in B$ to $S$.
In each of $k$ rounds match all still deficient vertices of $P$
(degree below $k$ in $T$) into $Q$ on unused edges and add the matching.
A deficient vertex has fewer than $k$ edges in $T$, including all its
edges to $S$. Thus its available degree into $Q$ is at least $2d/3-2k$,
whereas each vertex of $Q$ has at most $d/3+k$ neighbors in $P$.
Hall's theorem applies since $2d/3-2k\ge d/3+k$. On $B$ the degrees
in $T$ are in $[k,2k]$, on $S$ at least $d/3$, and $T[B]$ is bipartite.
Every component meets $S$ and contains at least $d/3$ vertices of $B$.

\emph{Targets.}
For $v\in B$ put $m_v=\min(d_v,2d)-d_T(v)+1$ and set
\[
 \alpha=\sum_{v\in B}1/m_v,\qquad \lambda=q/(q-2),\qquad
 X=\lceil\lambda\alpha\rceil .
\]
Since $(n-3xk)/(2d)\le\alpha\le n/(d-2k)$,
\[
 x/3\le X\le3x,\qquad
 X\le\sum_v 1/\min(d_v,2d)+O(1+nk/d^2+x/q).
\]
The error is $O_t(1+n/d^2)$. Include $d_v$ in every sum in anticipation
of adding one to all weights. Set the weights on $T$ to $X/2$.
In $J=G-E(T)$ take $m_v-1$ primary incidences at $v\in B$ and none
elsewhere. Give $J'$ weight $X$, the rest of $J$ zero.

For these sums $c$, $\lfloor c_v/X\rfloor$ is $d_{J'}(v)$ plus a fixed
shift. Lemma~\ref{lem:rank} with $A=B$, $M=2d$ and $W$ the full residue set gives an outcome with
at most $\alpha(w/X+2)+O(\sqrt n)$ sums of $B$ in every interval of
length $w$. Indeed the floors occupy at most $w/X+2$ consecutive
positions, and $M\alpha\ge|B|$. Sort $c_1\le\cdots\le c_{|B|}$ and set
$p_i=\max_{j\le i}(c_j+\lambda(i-j))$. Applying the bound to $[c_j,c_i]$
and using $X\ge\lambda\alpha$ gives
$0\le p_i-c_i\le\lambda(2\alpha+O(\sqrt n))$.
Choose distinct targets $b_i$ from the sets
$q\lfloor p_i/q\rfloor+\{1,\ldots,q-1\}$. Since $p_{i+1}-p_i\ge\lambda$
and $(q-2)\lambda=q$, at most $q-2$ vertices have the same set.
Every choice satisfies $|b_i-c_i|\le C_0(x+d)$. Here $C_0$ is independent
of $t$, since the shifts in Lemma~\ref{lem:rank} are deterministic,
$\lambda\le5/3$, $q\le d$, $\alpha\le 2x$ and $\sqrt n\le(x+d)/2$.

\emph{Congruences.}
The fixed contribution at $v$ is the integer
$F_v=c_v-\tfrac X2 d_T(v)=d_v+X d_{J'}(v)$.
Set $b_s=0$ on $S$. We choose the targets so that integer weights $z$
on $T$ satisfy $\sigma_z(v)\equiv b_v-F_v\pmod q$.
Use a spanning tree of each component and set $z=0$ off these trees.
By leaf elimination it suffices that the alternating sum of the demands
$b_v-F_v$ on each tree be zero modulo $q$. Reserve $q-1$ vertices of $B$ of one sign per tree
(possible since $d/3\ge2q$), assigning the others first.
Process one tree at a time. In each set with $a>0$ of its reserved
vertices at least $a+1$ choices remain. Omitting one of any $a+1$
gives $a+1$ distinct sums modulo $q$. By Cauchy--Davenport these
signed sums together cover all residues since $1+\sum a=q$.
Each set still has at least one more available value than the number of
unassigned vertices using it.

\emph{Separation.}
Use \eqref{eq:exchange} with $S_0=S$, $\tau=12q/d$.
Then $\|h_S\|_\infty\le36x/t$. For any $g$ with
$|d_T(v)g_v+\sum_{u\in N_T(v)\cap B}g_u|\le kD$ on $B$, write
$R=\|g_B\|_\infty$. On $Q$ at least half the edges go to $S$, giving
$|g_v|\le D+R/2$, hence on $P$ at most $2D+R/2$. Thus $R\le4D$.
For $h$ take $D=C_0(x+d)/k+\|h_S\|_\infty$, and for $r$ take $D=1/k$
by simplicity and opposite signs. The edges at $i,j$ alone give
energy at least $(2d/3)(1-4/k)^2\ge d/2$, so gaps on $S$ are at least $3q$.

For the new weights $f$ on $T$ and $v\in B$ we have
$\sigma_f(v)=b_v-F_v\equiv\sigma_z(v)\pmod q$.
Thus $(f-z)/q$ has integral sums on $B$. Round it to $y$ preserving
them by Lemma~\ref{lem:round}. Then $z+qy$
keeps the targets on $B$ and gives distinct multiples of $q$ on $S$,
each sum there changing by at most $q$. All weights on $T$ stay within
$2\|h\|_\infty+q\le(8C_0/t^2+288/t+1/t^3)x<X/2$ of $X/2$ for large $t$.
Adding one everywhere proves the bound.
\end{proof}

\section{Reduction and two constructions}\label{sec:table}
If Theorem~\ref{thm:main} fails, there is a sequence of graphs with
$s(G)-N/d\to\infty$, where $N$ is the original order and $d$ the
original minimum degree. It suffices to bound this difference on one
infinite subsequence. We shall pass to subsequences without further mention.
By Nierhoff~\cite{N}, $s(G)\le N-1$ for $N\ge4$, so we may assume
$N\to\infty$ and $d\ge2$.

If $d\to\infty$, put $n=N$, $K=0$. Since
$1/d-1/\min(d_v,2d)\ge\min(d_v-d,d)/(2d^2)$, Lemma~\ref{lem:dense} gives
\[
 s(G)-n/d+\frac{1}{2d^2}\sum_v\min(d_v-d,d)\le C_1(1+n/d^2)
\]
for an absolute $C_1$. Thus $n/d^2\to\infty$ and
$\sum_v\min(d_v-d,d)\le 2C_1(d^2+n)=O(n)$ eventually.
If $d$ does not tend to infinity, some value of $d$ occurs infinitely
often. Fix this value. Remove the $d$-regular components, leaving
a graph still called $G$, of order $n$. Section~\ref{sec:regular}
will give the removed union an irregular weighting with maximum
$K\le (N-n)/d+O_d(1)$, taking $K=0$ for the empty union. On the remaining graph $d$ is only a lower bound on the minimum degree.

In either case put $x=n/d$. On the remaining graph we need distinct sums
above $dK$ using weights at most $K+x+O(1)$. The implied constant may depend
on $d$ when $d$ is fixed. If $n=0$ we are done. For bounded positive $n$, start at $K+1$
and use the integer additions in Section~\ref{sec:excess}. Assume $n\to\infty$.
For fixed $d$ and
$h=|\{v:d_v>d\}|=\Omega(n)$ use Section~\ref{sec:slack}.
Otherwise, if $d$ is fixed, pass to a subsequence on which $h=o(n)$.
\par\Needspace{6\baselineskip}
This leaves the following two cases.
\begin{itemize}
\item[(G)] $d\to\infty$, $K=0$, $d=o(x)$ and
$\sum_v\min(d_v-d,d)=O(n)$,
\item[(F)] fixed $d\ge2$, $h=o(n)$ and $o(n)$ components.
\end{itemize}
After the removal in (F) each remaining component contains a vertex of degree greater
than $d$, so the number of components is at most $h$.
Both cases have $\sqrt n=o(x)$.

For a graph $J$ write $e_J(X)$ for the number of edges within $X$,
$e_J(X,Y)$ for the number between disjoint sets $X,Y$, and $d_J(v,X)$
for the number of neighbors of $v$ in $X$.
Take an edge-minimal spanning subgraph $P$ of minimum degree at least
$d$. Write $D_v=d_P(v)$, $H=\{v:D_v\ge3d\}$ and $B=V\setminus H$.
Every edge of $P$ has an end of $P$-degree $d$, so $H$ is independent.
There are $o(n)$ components of $P$, by size in (G) and because in (F)
every new component contains a deleted edge endpoint of original
degree greater than $d$. Put $\beta=1/2000$. For $e_P(B)<\beta nd$
use Section~\ref{sec:few}. Otherwise use the grid in
Sections~\ref{sec:many}--\ref{sec:pairs}. In particular the grid
applies directly to fixed-degree regular graphs with $o(n)$ components.

\paragraph*{Stars.}
Unless otherwise stated, all interval positions, group parameters $u$
and weights $W_e,z_e$ are integers. A minimal edge cover consists of
disjoint stars, since every cover edge has an end of cover degree one.
Split off any number of pairs of leaves, leaving $s\ge1$ leaves at each
center. Each pair and each retained star is a group with its own integer
parameter $0\le u<L$. Give a
split pair weights $u,L-1-u$, absorbing the constant total at the
center into its offset.

To form the trial graph $J$, delete all star edges and add $s-1$ new pendant
edges at each center, primary at both ends. Use weights $W_e=L$ or
$0$ on nonstar edges according as they are selected in $J'$ or not.
With $a$ selected pendants give the retained star edges weights
\begin{equation}\label{eq:star}
 W_i=\left\lfloor\frac{aL+u+i}{s}\right\rfloor\quad(0\le i<s),
 \qquad \sum_i W_i=aL+u.
\end{equation}
The pendant count is uniform on $\{0,\ldots,s-1\}$ and independent of the
experiment at each retained original leaf, by deletion of its star edge.
For independent uniform $u$ each $W_i\bmod L$ is uniform, since
$aL+u$ runs through $sL$ consecutive integers. The pendants themselves
are used only in the experiment.

\paragraph*{Trees.}
Root a spanning tree of each component, with alternating signs $\eps_v$.
Integer changes $b_v$ in its sums are realizable on the tree exactly
when $\sum_v\eps_v b_v=0$. Indeed each edge cancels in this sum, and
the change on the parent edge of $v$ is then
\begin{equation}\label{eq:tree}
 \eps_v\sum_{w\in T_v}\eps_w b_w
\end{equation}
for the subtree $T_v$, by cancellation at the children.
Any subset can be paired along edge-disjoint tree paths, leaving at
most one vertex over. Work upwards, pairing the vertices received from
the children and the current vertex if eligible, passing up at most one.

\paragraph*{The grid.}
In the grid, form the cover and the trial graph $J$ from $P$.
Extend the cover to a spanning forest of $P$. Splitting off pairs of
leaves and deleting trial edges do not change this forest.

For an odd constant $p=2m+1$ and a constant $C_2$ chosen below, round
$K$ up to a multiple of $p$. Take $L$ least even with $pL\ge x+C_2$.
Add $D=pdL-n$ dummy vertices, where $C_2d\le D<(C_2+2p)d=o(L)$.
Use weight $2p$ outside $P$. On $P$ we use weights of the form
\begin{equation}\label{eq:weights}
 K+2p+pW_e+z_e,\qquad -1\le W_e\le L+3,\qquad |z_e|\le p-1 .
\end{equation}
Before the corrections $z$, dividing sums by $p$ and subtracting
$(K/p+2)d$ gives the cell $(i,j)$ of each vertex by
\[
 a_v+\sigma_W(v)\equiv iL+j\pmod{dL},\qquad
 a_v=2(d_v-d)+(K/p)(D_v-d),\qquad 0\le i<d,\quad0\le j<L .
\]
We may absorb fixed weights into offsets and translate all offsets
equally. We want exactly $p$ vertices in every cell, counting dummies.

\begin{lemma}\label{lem:split}
Let $p=2m+1$ be a positive odd integer. Give the vertices of a forest
signs $+1,-1$ alternating along its edges. Partition these vertices
and any additional dummy vertices into cells of size $p$. Suppose one
vertex in each cell is marked and each tree has an even number of
unmarked vertices of each sign. Then we can assign the integers
$-m,\ldots,m$ once each in every cell, with zero at the marked vertex,
so that the values at the forest vertices are the incident sums of
integer edge weights $z_e$ satisfying $|z_e|\le 2m$.
\end{lemma}
\begin{proof}
For $m=0$ take $z=0$. Otherwise pair the unmarked vertices along
edge-disjoint paths separately for each sign in each tree. Pair the
unmarked dummies arbitrarily, since both the total number of unmarked
vertices and the number on the forest are even. Joining paired
cells gives a $2m$-regular multigraph, counting loops twice.
Orient Euler tours and split each vertex into outgoing and incoming
copies. The resulting $m$-regular bipartite multigraph decomposes by
Hall into $m$ perfect matchings, hence the original into cycle covers.

On cover $j$ give each pair changes $+j,-j$ at tail and head. With
zero on the marked vertex each cell uses $-m,\ldots,m$ once. Discard
dummy changes. Signed changes cancel on every tree, and at most one
pair per sign crosses a subtree boundary, so \eqref{eq:tree} costs at
most $2m$ on each edge.
\end{proof}

Apply the lemma to the spanning forest of $P$, taking $z_e=0$ off
the forest. In \eqref{eq:weights} equal initial sums belong to the same
cell, whereas unequal initial sums differ by at least $p>2m$.
Thus the corrected sums are pairwise distinct.

\section{Choosing the stars}\label{sec:many}
Assume $e_P(B)\ge\beta nd$. We need two disjoint families in $P[B]$,
each of size $\Omega(n)$. The first consists of single edges, the
second of two-edge stars centered at vertices of $P$-degree $d$.
In (F) the second family may also use single edges with a center of
$P$-degree $d$ adjacent to $H$.

\paragraph*{A common selection argument.}
First find $\Omega(n)$ disjoint candidates for the second family,
each of which is a single edge or can be shortened to one.
Call a candidate safe if deleting its vertices leaves no isolated vertex.
We require safety both before and after shortening.

In (G) take a maximal family of $z$ disjoint two-edge stars of the
required kind. Removing them loses at most $9dz$ edges of $P[B]$.
Each remaining edge has an end of $P$-degree $d$, which by maximality
has at most one remaining neighbor in $B$. Thus
$\beta nd\le9dz+n$, and safety follows from $d>3$.

In (F) there are $\Omega(n)$ vertices $v$ incident with an edge of
$P[B]$. Exclude the $o(n)$ vertices in components of $P$ of order
at most four, and vertices of $B$ of original degree greater than $d$
and their $B$-neighbors, also $o(n)$ by bounded degree in $P[B]$.
If $v$ sees $H$, take a single edge in $P[B]$ at $v$. This is safe
even for $d=2$, since $v$ then has only one neighbor in $B$.
Otherwise all neighbors of $v$ have degree $d$. For $d=2$ we may take both, since
failure for the triple or a shortened edge would give a component
$C_4$ or $K_3$. For $d=3$ a vertex isolated by deleting $v$ and two
neighbors must be its third neighbor, adjacent to both chosen ones.
Failure for every choice would give a $K_4$ component. For $d\ge4$
every choice works. Bounded degree in $P[B]$ now gives $\Omega(n)$
disjoint candidates greedily.

Use half the candidates as single edges for the first family, shortening
them if necessary. Keep the others for the second family. Select each
candidate independently with small constant probability $\xi$. At each
$v$ hit by at least
$t_v=\max(2,\lceil D_v/6\rceil)$ selected stars (a hit means meeting
$N_P(v)$), discard all stars hitting it. The expected number discarded
is at most
\[
 \sum_v D_v\binom{D_v}{t_v}\xi^{t_v}
 \le\sum_v D_v(6e\xi)^{t_v}=O(\xi^2 n).
\]
Here $D_v\le6t_v$ and we take $6e\xi\le1/2$, so each summand is
$O(\xi^2)$ uniformly. For small enough $\xi$ both families can thus
retain $\Omega(n)$ stars by Chernoff and Markov.
By safety, a remaining vertex hit at most once still has a neighbor.
A vertex hit at least twice
has lost fewer than $D_v/2$ neighbors. In (G) all remaining degrees
are at least $D_v/2$ for large $d$.

\paragraph*{Bounded groups and offsets.}
Cover the rest by a minimal edge cover. In (G) first let each remaining
vertex choose a neighbor so that $v$ is chosen at most
$\lceil2D_v/d\rceil$ times. Uniform fractional choices respect these
capacities, so Hall's theorem gives an integral choice. Take an
inclusion-minimal cover among the chosen edges. Split off leaf pairs at centers in $H$ and, in (F),
at all centers of $P$-degree above $d$, leaving one or two leaves.
Thus group size is at most $g=8$ in (G), since centers in $B$ have
at most $1+\lceil2D_v/d\rceil\le7$ cover edges, and at most
$g=\max(8,3d)$ in (F).

Extend the star cover to a spanning forest of $P$ as in
Section~\ref{sec:table}. Choose one representative per sign class of each tree,
taking the ends of a tree edge
between groups when possible. Otherwise take the center and one leaf
of the sole star, which has at least two leaves. Set aside all groups
containing representatives or vertices with $d_v>d+b$, where
$b=\lfloor\sqrt d\rfloor$ in (G) and $b=0$ in (F).
These contain $o(n)$ vertices by the component and excess bounds,
including every retained group centered in $H$.

In (G) choose a set $T$ by independent sampling at rate $3/\sqrt d$.
Each vertex still considered has $d-O(1)$ or more nonstar neighbors.
By Chernoff we can have $|T|=o(n)$ and just $o(n)$ such vertices with
fewer than $b$ nonstar neighbors in $T$. Set aside groups meeting $T$
or containing these exceptions. For every remaining $v$ add two to
$W$ on $d+b-d_v$ nonstar edges to $T$ without removing them from the
experiment. Absorb these additions at both ends and subtract $2b$ from
all offsets. Every remaining vertex now has offset zero, as it already
did in (F). Call these groups ordinary.

Fix $\kappa>0$ so that each family retains at least $\kappa n$ ordinary
stars. We can use absolute constants in (G). Activate
$r=\lfloor\delta_0 n\rfloor$ ordinary stars of the second family for
a constant $\delta_0<\kappa$ chosen below. For active stars omit the pendants and formula~\eqref{eq:star}.
We choose the star weights directly after balancing the rows.
For each active single edge also remove from the experiment
one edge from its center to $H$, giving it weight $W=L/2$. Count this
at its end in $H$ now and at its center when moving centers.
The $Q\ge\kappa n$ ordinary inactive single-edge stars are called
main pairs, excluding split pairs of leaves.

\section{Filling the grid}\label{sec:pairs}
We first put exactly $pL$ vertices in each row. The excess in each
initial interval of rows determines how many active centers must move.
We then assign a small fraction of the main pairs by integral flows
and distribute the remaining pairs by cycle covers. Finally we choose
the marks required by Lemma~\ref{lem:split}.

Put $c=\kappa/32$ and $E=6g$. Fix an odd $p$ large enough that
\begin{equation}\label{eq:constants}
 7E/p<c/8,\qquad \delta_0=1/(40p)<\kappa .
\end{equation}
Take $C_2=2A+2$, where $A$ is a positive integer chosen in Step~2.
In (G) we fix $\kappa$, then $p$ (hence $\delta_0$), then $A$ and $C_2$,
all independently of $n$ and $d$.
In particular $L\sim x/p$ and $\sqrt n=o(L)$.

\paragraph*{Step 1. Initial rows.}
Fix the groups, active stars and primary incidences before sampling
the trial variables. Make all $d-2$ trial incidences at active centers primary. In (F)
vertices with $D_v>d$ may have lost further edges to active centers.
Use only their pendant incidences as primary and omit these $o(n)$
vertices from rank estimates. At all other original vertices take
$d-1$ primary incidences including the pendants. Indeed leaves and
unsplit inactive centers have $D_v-1$ trial edges and at most $d-1$
pendants. Split centers in (G) have at least
$D_v-1-\lceil2D_v/d\rceil\ge d-1$ nonstar edges and at most one pendant.

Defer the active weights. For inactive ordinary retained stars with $s\ge2$
restrict $u$ to $[0,L-g)$ so no leaf weight reaches $L$.
Thus ordinary rows are $d_{J'}(v)\bmod d$, uniform on $[0,d)$
except at active centers where they are uniform on $[0,d-1)$.
For a group set aside, write the row as $(d_{J'}(v)+t_v)\bmod d$
where $t_v=\lfloor(a_v+w)/L\rfloor$ with $w=u$ at the center
and the star weight at a leaf. The pendant term $aL$ at the center
is already counted. Partition $[0,L)$ before the experiment according
to all these floors for each possible $a$. Each floor has at most
two values, so a largest part retains $\Omega_g(L)$ choices.
The only random shifts are now at retained leaves. Their dependence
on the center and pendant variables is allowed in Lemma~\ref{lem:rank}
since the center edge was removed and at most $g$ rules use each
variable. Use $M=m_v=d-1$ on active centers and $M=m_v=d$ elsewhere
with the omissions above. In particular, for $d=2$ every active
center starts in row zero. Even at omitted vertices $m_v\le2d$, and
$m_v=2$ at each new pendant vertex.

\Needspace{8\baselineskip}
\paragraph*{Step 2. Balancing the rows.}
Put one dummy in each row and divide $D-d$ more as equally as possible
between the extreme rows. Let $y_k$ be the excess over $kpL$ in the
first $k$ rows, and $r_k$ the number of active centers in row $k-1$.
We need
\begin{equation}\label{eq:rows}
 0\le y_k\le r_k\qquad (1\le k<d).
\end{equation}
Moving $y_k$ such centers one row forward then fixes just this prefix.
Reverse the $d-1$ possible rows for active centers and all $d$ rows
for everyone else. The first $d-k$ positions then have excess $r_k-y_k$,
as they include the centers in row $k-1$ and everyone in rows $k$ and above. Thus only a lower bound is needed in either order.

Replacing the counts by uniform ones, either prefix of length $k$ has
excess
\[
 \frac{(n-r)k}d+\frac{rk}{d-1}+k+\frac{D-d}2-kpL+O(1)
 =\frac{D-d}2+\frac kd\left(\frac r{d-1}-(D-d)\right)+O(1)
 \ge Ad+\frac{\delta_0 xk}{2d}
\]
eventually, since $D=o(x)$ and $D\ge(2A+2)d$.
In (F) the error is $o(x)$ with high probability, including omitted
vertices. In (G) the maximum error for $h\le k<2h$ has fourth moment
$O((xh)^2)$ by Lemma~\ref{lem:rank} on the first or last $\min(2h,M)$
positions. Hence the failure probability is at most
\[
 O\left(\sum_{\substack{h=1,2,4,\ldots\\h<d}}
       \frac{(xh)^2}{(Ad+\delta_0 xh/(2d))^4}\right)
 =O\big((A\delta_0)^{-2}\big).
\]
Indeed with $z=\delta_0 xh/(2Ad^2)$ the summands are at most
$4(A\delta_0)^{-2}\min(z^2,z^{-2})$, summable geometrically.
Since $z$ doubles with $h$, the sum of the minima is at most $8/3$.
In (G) we may take $b_0=g=8$ in Lemma~\ref{lem:rank}, uniformly in $A$
and $L$. Thus we can fix $A$ independently of $n,d$ so that the failure
probability is less than $1/2$. In (F) take $A=1$.

\paragraph*{Step 3. The supply of pairs.}
Orient each main pair in advance. Let $F_{ij}$ count those from row
$i$ to row $j$. For a pair $vw$ expose all variables except $U_v,U_w$.
Since $vw$ was deleted, prescribed rows specify spacings among the
$d-1$ primary thresholds at each end. Each index depends only on
the local extra count, independent of those thresholds. A given
spacing is shorter than $1/(4d)$ with probability
$1-(1-1/(4d))^{d-1}\le1/4$ by uniform order statistics.
By the union bound, with probability at least $1/2$ both lengths are at least
$1/(4d)$. Conditional independence of the two remaining uniforms gives
\[
 \E F_{ij}\ge Q/(32d^2)\ge cx/d.
\]
Each pair uses $O(d)$ variables, since $d_v\le d+b$ at its ends,
and each variable enters $O(d)$ pairs. Thus only $O(nd^2)$ pairs
of distinct main edges may be dependent. For any two of them the probability of
agreeing in both rows is at most $d^2 O(d^{-4})$ by \eqref{eq:joint}
on their four ends. Dropping the products of the means bounds their
covariance contribution, summed over $(i,j)$, by this probability.
Including the $O(n)$ diagonal terms gives $\E\sum_{ij}(F_{ij}-\E F_{ij})^2=O(n)$.

Write $R=F-\E F$. By Markov's inequality and Lemma~\ref{lem:rank} on tails and heads,
with high probability
\begin{equation}\label{eq:matrix}
 \sum_{ij} R_{ij}^2=o(x^2),\qquad
 \max_i\left(\left|\sum_jR_{ij}\right|
              +\left|\sum_jR_{ji}\right|\right)=o(x).
\end{equation}
The same lemma gives, uniformly per row, $o(L)$ vertices set aside,
at most $2r/d+o(x)$ active leaves and at most $r/(d-1)+o(x)$ active
centers before moves. For ordinary groups other than active stars
and main pairs, count each position of each kind and size separately.
If a position occurs $f$ times it has $f/d+o(x)$ vertices in each row.
For a retained leaf, specifying also the pendant count $a$ gives
$f/(sd)+o(x)$ per row. Indeed the independent uniform pendant counts
give $f/s+o(n)$ such leaves, and this membership rule is allowed for
the same reason as the shifts. All these estimates hold simultaneously
with high probability since there are boundedly many applications
and $\sqrt n=o(x)$. Fix such an outcome satisfying \eqref{eq:rows}
and choose the centers to move.

\paragraph*{Step 4. A flow criterion for one column.}
Suppose a column has an even number of vacant places, with between
$2b'$ and $6b'$ in each row for some positive integer $b'$. In each row
suppose that the number of ends already used plus the number of places
now requested is at most $cx/8$.
We can fill the column with unused main pairs without changing rows.
Split the places in each row as
evenly as possible between tails $u_i$ and heads $v_i$, alternating
odd remainders so totals agree. All entries are in $[b',3b']$.

Let $F'_{ij}$ count the unused pairs from row $i$ to row $j$.
Write $F'(S,T)=\sum_{i\in S,j\in T}F'_{ij}$ and use the same convention
for $F,R$. By the max-flow min-cut theorem and integrality, it suffices that
\[
 F'(S,T)\ge u(S)-v(T^c)
\]
for all sets $S$ of left rows and $T$ of right rows, where
$u(S)=\sum_{i\in S}u_i$ and similarly for $v$. This is the cut condition for arcs of capacities $u_i,F'_{ij},v_j$
in succession. For a positive right side transpose if necessary so
$|S|\le|T|$, using $u(S)-v(T^c)=v(T)-u(S^c)$.
The transposed estimate uses the column sums in \eqref{eq:matrix}
and counts used heads instead of tails. Since $b'\le u_i,v_i\le3b'$, we have $|T^c|<3|S|$ and hence $|T|>d/4$. By \eqref{eq:matrix},
\[
 |R(S,T)|\le o(x)|S|+
 \sqrt{|S||T^c|\sum_{ij}R_{ij}^2}=o(x|S|).
\]
Consequently $F(S,T)\ge(cx/4-o(x))|S|$, more than the used tails
in $S$ and $u(S)$ combined. This proves the criterion at every step.

\paragraph*{Step 5. Reserving the zeroes.}
Each tree sign class needs a choice of marking its representative or
a partner in the same cell. These cells must be distinct, and each
real partner should belong to a later class in some order.

Let $h_i$ count representatives in row $i$ and put $b'=\max_i(h_i-1)_+=o(L)$.
If $b'>0$, use the flow argument of Step~4 with $u_i=v_i=b'$ to select pairs.
Since no column is assigned yet, $2b'$ may exceed $p$. Designate $(h_i-1)_+$ of the tails in each row
and release all other pairs. At most $2b'=o(L)$ ends per row remain
reserved, including heads. Reserve one dummy per occupied row even if $b'=0$.
While $t$ classes remain, each occupied
row with $h$ remaining representatives has $h-1$ unused designated tails.
All these tails belong to remaining classes. With $a$ occupied rows
there are $t-a<t$ tails, so some class contains none. Give its representative
a tail in its row, or the dummy if last there, and remove the class.
No unused designated tail is lost when this class is removed.

Place each group set aside together with its representatives' partners
and their main pairs. A dummy partner follows its representative, as
do both ends of a partner pair by giving the pair weight equal to the
representative's column. Avoid cells used by previous groups and their
companions. There are $o(L)$ such vertices per row, and a forbidden column
excludes at most $g$ parameters per vertex by \eqref{eq:star}, since
centers and split leaves use translates of $\pm u$. Thus $o(L)$ choices
are lost out of $\Omega_g(L)$. If two representatives belong to one
group, the whole tree is one star with $s\ge2$. Their column difference
is a constant plus $u-\lfloor(aL+u+i)/s\rfloor$ modulo $L$.
Before reduction this expression is nondecreasing, ranges over less than $L$ and takes
each value at most twice, so avoid equality too. Other coincidences
are harmless since each group with companions has size at most
$g+4\le2g$. As $D>d$, keep one uncommitted dummy for the end and
place all others still unused in fresh cells in their assigned rows.

\paragraph*{Step 6. Placing the other stars.}
For an active center moving up one row, choose its free star weights
independently and uniformly in $[L/2,L)$, otherwise in $[0,L/2)$.
The second weight in the single-edge case is already $L/2$.
The total is at least $L$ precisely for moving centers and stays below $2L$.
Leaves keep their rows. Each column has probability at most $2/L$
per vertex. Since a row can receive centers from two initial rows,
the expected active contribution per cell is at most
\[
 \frac2L\left(\frac{2r}d+\frac{2r}{d-1}+o(x)\right)
 \le 12\delta_0p+o(1)<1 .
\]

For remaining ordinary groups except main pairs take $u$ uniform in
$[0,L)$ for split pairs and $[0,L-g)$ for stars. Their expected
contribution to $(i,j)$ is $c_j+o(1)$ uniformly, where
\[
 c_j\le\frac{n-2Q}{d(L-g)}\le(1-\kappa)p .
\]
Indeed in each position replace its row count by $f/d$, or by
$f/(sd)$ for each specified $a$ at a leaf. The error per cell is
$o(x)O_g(1/L)=o(1)$ by the preimage bound. With these counts each
position has the same distribution in all rows, with a uniform
pendant count for leaves. Before restricting $u$ the column was
uniform by \eqref{eq:star}, so its probability is now at most
$1/(L-g)$.

Round these distributions and those of active stars together with
error at most $2g$ per cell by the method of Beck and Fiala~\cite{BF}. An option
specifies all weights of one group and has cell coefficients summing to at most $g$. With $f$ positive options left in undecided groups preserve
their group sums and all cell loads whose remaining coefficient sum
exceeds $2g$. These give at most $f/2$ group equations and fewer than
$f/2$ cell equations. Move in a null direction until an option vanishes,
fixing forced choices. Once dropped, a cell can change by at most $2g$.

Vacancies per cell thus differ from $p-c_j$ by at most
$4g+1+o(1)<E$, including the groups set aside and dummies placed.
Reserve in each cell of column $j$ the largest even number
$b_j\le p-c_j-5E$ of places, positive by \eqref{eq:constants}.
This leaves between $4E$ and $7E$ unreserved places per cell.

\paragraph*{Step 7. Parity and completion.}
Choose one end of each unused main pair and pair the chosen vertices
along edge-disjoint tree paths. There are $(Q-o(n))/2>L$ paths,
since partner pairs cost $o(L)$ ends per row, there are $o(n)$
trees, and $Q\ge\kappa n$ with $\kappa p>1792E$.

A fresh path lets us fill $1,2,1$ places in three consecutive columns
$j,j+1,j+2$. Add alternating $+1,-1$ to $W$ along the path. Only its
ends change sums, each by $\pm1$. Use one endpoint pair for columns
$j,j+1$ and the other for $j+1,j+2$. For columns $k,k+1$ give the pair
initial weight $k$ if the chosen end gains one, $k+1$ otherwise.
The other end was not chosen. Thus neither end changes row. Path changes
are superimposed on the full initial weights, even those fixed later.
In particular the fixed additions already in the offsets count only once.

For $j=0,\ldots,L-3$ do this if the number of unreserved places
left in column $j$ is odd. Earlier columns stay fixed. The remaining total is odd (pairs
and one dummy), so put the dummy in its assigned row in the odd one
of the last two columns. Each column has lost at most $1+2+1+1=5$
places. All unreserved column totals are now even and each cell has
between $4E-5$ and $7E$ places. Fill these columns successively by
the flow with $b'=2E-3$. Paths and requests together use at most
$7EL$ ends per row, and $7EL+o(L)<cx/8$ even including partners.
Thus Step~4 applies even after all earlier choices. Each assigned pair
takes its column as initial weight.

Forgetting orientations and counting loops twice, the exact row
totals leave a regular multigraph of unused pairs on rows,
of degree $\sum_j b_j$. Decompose it as in Lemma~\ref{lem:split}
and put $b_j/2$ cycle covers in column $j$, using weight $j$.

Mark one vertex arbitrarily per cell except those saved for the
representatives. In the removal order mark the representative if its
class has an odd number still unmarked, and its partner otherwise.
Later steps cannot affect this class. Lemma~\ref{lem:split} applies.
Before path changes $0\le W_e\le L+2$ including the additions to $T$,
so \eqref{eq:weights} holds. Every edge of $P$ has weight between
$K+1$ and $K+pL+6p$. Thus all sums exceed $dK$ and even allowing for
rounding $K$ up to a multiple of $p$, the largest weight is below $K+x+C_2+9p$.

\section{Filling an interval from its two ends}\label{sec:few}
Let $P$ be as in Section~\ref{sec:table}, with $d\ge2$. Suppose $V(G)$
has a partition $Y,Z,U$ such that $|Y|+|Z|\le n/80$. Suppose also that
each $y\in Y$ has at least $100d$ neighbors in $U$ in $P$, and each
$v\in U$ has at least $0.9d$ neighbors in $Y$ in $P$ and satisfies
$d_v\le n/100$. Since $D_y>d$ on $Y$, minimality of $P$ gives $D_v=d$
on $U$. We prove that
\begin{equation}\label{eq:single}
 s(G)\le1+L,\qquad L=\lceil(n-|Y|-1)/d\rceil .
\end{equation}
More generally, start with weight $1+K$ on $P$ and one elsewhere, where
$K\ge0$ is an integer. We use additions in $[0,L]$ on $P$ only. Subtract
$dK$ from every sum. The initial sums are $d_v+K(D_v-d)>0$, equal to
$d_v$ on $U$. Taking $K=0$ gives \eqref{eq:single}.
Note that $n\ge100d\ge200$ and $0.98n\le dL\le1.01n$.

Put $S=Y\cup Z$. For each $y\in Y$ mark $k=100d$ neighbors in $U$,
and for each vertex of $Z$ mark any $k=d$ neighbors, all in $P$.
Choose each vertex of $U$ independently with probability $1/8$ to form
$A$. Enlarge $A$ until each marked set contains at least $\max(2,k/10)$
vertices of $A\cup S$. Since the vertices in $S$ count automatically,
the initial count dominates a binomial variable $X$ with parameters
$k,1/8$. Even after rounding up the requirement, the expected number
added per set is at most
\[
 2+\E(k/10-X)_+\le 2+\frac{\Var X}{4(k/8-k/10)}<4,\qquad X\sim{\rm Bin}(k,1/8),
\]
where we used $(z-a)_+\le z^2/(4a)$ for $a>0$.
We may take $|A|\le n/8+4|S|\le7n/40$.

\paragraph*{The two ends.}
Order $U\setminus A$ by degree in $G$ and split this order into two parts
as evenly as possible. Let $a$ be an integer median of these degrees.
Each part has at least $0.4n$ vertices. Use the interval $I=a+[0,dL]$.
For $k=0,\ldots,m-1$, where $m=\lfloor dL/4\rfloor$, first choose
an unused vertex from the lower part for the sum $a+k$, then one
from the upper part for $a+dL-k$. Require at most $q=\lfloor k/L\rfloor$ previously chosen
neighbors in the opposite part, counting only edges of $P$. At most $(k+1)d/(10(q+1))\le dL/10$
choices are forbidden, since each earlier vertex in the opposite part
has at most $d/10$ edges of $P$ outside $Y$. There is a choice since
$m+dL/10<0.4n$.

At the lower vertex give all still free edges of $P$ not going to $Y$
addition zero, and at the upper vertex give them $L$. Defer the edges
to $Y$. Edges to earlier vertices in the same part already have
the indicated addition. The lower vertex now has sum at most $a+qL\le a+k$, and the
upper vertex can reach at least $a+dL-qL$. The two other inequalities
follow from $0.9dL>a+m$ and $n/100+0.1dL<a+dL-m$. Thus each prescribed
sum is attainable by varying the additions on the edges to $Y$.

\paragraph*{The middle of the interval.}
Start the free additions at zero. If $Z$ is nonempty, separate its sums using only the edges of
$P[S\cup A]$ incident with $Z$. Use the consequence of \eqref{eq:exchange}
for integer additions, with $S_0=Z$ and no prescribed sums. The degrees on $Z$ in this graph are at least
$\max(2,d/10)$, so the additions are at most $\lceil80|Z|/d\rceil\le L$,
since $80|Z|\le n-80|Y|$ and $Y\ne\varnothing$. Fix all remaining free additions
at zero except those on edges between $U$ and $Y$.

Delete the sums of $Z$ from $I$ and discard further middle positions
if necessary to leave $|U|$ positions. This is possible since
$dL+1\ge n-|Y|$ and $2m<|U|$.
Realize each surviving end sum at its chosen vertex by integer additions
on the deferred edges to $Y$. Assign the
remaining vertices of $U$, including any whose end positions were deleted,
bijectively to the remaining middle positions. For each such vertex the
total still needed on the edges to $Y$ lies in
\[
 [m-n/100-dL/10,dL-m+n/100]\subseteq[0.13dL,0.77dL],
\]
since $(n/100+1)/(dL)<0.02$. Use integer additions on the edges to $Y$
except at $A$, where equal division gives additions in $[0.13L,0.86L]$.

Apply \eqref{eq:exchange} on $A\cup S$ with just the edges between $A$
and $Y$, so the vertices of $Z$ are isolated in this auxiliary graph. Take $S_0=S$, $\tau=1/d$
and the current sums on $A$ as targets. Both $h$ and $r$ on $A$ are then
negative neighbor averages. For a swap involving $y\in Y$, a neighbor
in $A$ of adjustable degree $s\ge2$ contributes $2$ to the energy if
common to the two vertices, and $1-1/s$ otherwise. Each $y$ has at least
$10d$ such neighbors, since its marked set is contained in $U$ and
every vertex of $A$ has at least $\lceil0.9d\rceil\ge2$ neighbors
in $Y$. Hence the gaps in $S$ involving $Y$ are at least $10d/(4d)=5/2$.

The adjustable sums on $A$ are integral, since the targets and all fixed
contributions are integral. Round by Lemma~\ref{lem:round} preserving
these sums. The gaps remain positive, and the sums on $Z$ are unchanged.
Each addition between $A$ and $Y$ changes by at most $|S|/d+1<L/40$,
including rounding, since $|S|+d\le n/80+n/100$ and $dL\ge0.98n$.
Hence the sums on $Y$ exceed $10d(0.13-1/40)L>1.02n\ge\max I$.

\paragraph*{Finding the partition.}
Given $S\subseteq V(G)$, let $W=V(G)\setminus S$ and
$W_0=\{v\in W:d_v\le n/100\}$. Choose $Y\subseteq S$ and $U\subseteq W_0$
maximizing $F=e_P(U,Y)-0.9d|U|-100d|Y|$. Comparing with the result of deleting a vertex
of $U$ or $Y$ gives the two degree conditions, whence $D_v=d$ on $U$. Comparing with the
choice $Y=S$, $U=W_0$ and summing $d_P(v,S)\ge d-d_P(v,W)$ over $W_0$
gives
\[
 d|U|/10\ge F\ge d|W_0|/10-2e_P(W)-100d|S|.
\]
For $Z=V(G)\setminus(U\cup Y)$ this yields
$|Y|+|Z|\le1001|S|+20e_P(W)/d+|W\setminus W_0|$.
In (G) and (F) only $o(n)$ vertices satisfy $d_v\ge2d$, and eventually
$n/100\ge2d$. Taking $S=H$, we have $W=B$, $|H|=o(n)$ and
$|W\setminus W_0|=o(n)$. If $e_P(B)<\beta nd$, then
\[
              |Y|+|Z|\le 20\beta n+o(n)=n/100+o(n)<n/80 .
\]

\section{Many vertices above the minimum degree}\label{sec:slack}
Here $d$ is fixed and a positive proportion of the vertices have degree
greater than $d$. We can leave a fixed fraction of each cell unused.
The next lemma uses this freedom to separate sums within cells while
keeping the signed change zero on each of a collection of short blocks.

\begin{lemma}\label{lem:blocks}
For every positive integer $b$ and $0<\alpha<1$ there is a
$p_0=p_0(b,\alpha)$ with the following property. Let $p=2m+1\ge p_0$
be odd. Let each element $v$ of
a finite set have a sign $\eps_v\in\{-1,1\}$. Partition the set into at most
$b$ cells of size at most $(1-\alpha)p$, and also into blocks of
sizes $3,4,5$. Then there are integers
$y_v\in[-m,m]$ summing to zero in each block, with the $\eps_v y_v$
distinct within each cell.
\end{lemma}
\begin{proof}
Weight each zero-sum integer triple in $[-m,m]^3$ by its largest
absolute entry. With first entry $t\ge0$ the second ranges from
$-t$ to $0$ for maximum $t$, and equals $-s$ or $s-t$ for maximum
$s>t$. Thus for either sign of the first entry the total weight is
\[
 t(t+1)+2\sum_{s=t+1}^m s=m(m+1).
\]
Thus after normalization each coordinate is uniform and any two prescribed coordinates
have probability $O(p^{-2})$. To gain a coordinate, replace an entry $u$
by the first two entries of a fresh triple conditioned on its third
being $-u$. The sum is unchanged. Averaging over uniform $u$
restores the original triple law, giving uniform marginals and the pair
bound for two new entries. For a new and an old entry, use the
$O(1/p)$ bound on each new conditional marginal. Repeat once for
blocks of size five.

A slot consists of a cell and a signed value $\eps_v y_v$.
Reserve $|y|\le\lfloor\eta p\rfloor$ for a small fixed $\eta>0$.
For each ordered type $i$ of block (cells and signs), condition the law
on avoiding the reserve and repeated slots. Each coordinate hits the
reserve with probability at most $2\eta+1/p$, and each pair coincides
in a slot with probability $O(1/p)$ by summing the pair bound over
the $p$ values. Write $\mu_i$ for the resulting law
of the set $E$ of $k_i$ slots used by a block of type $i$, where
$k_i$ is its size. Let $n_i$ be the number of such blocks. For a slot $v$
write $\mu_i(v)=\Prb(v\in E)$. Before conditioning, each element
of its cell contributes $1/p$ to the expected number of uses of $v$.
Hence, for small enough $\eta$ and large $p$, its load satisfies
\[
 \sum_i n_i\mu_i(v)\le\frac{1-\alpha}{1-O(\eta+1/p)}\le1-\alpha/2.
\]

Fix a small $\theta>0$, put $\rho=1-\theta$ and run a fixed number of
rounds. In each round, conditional on the past, the remaining blocks act
independently. Each proposes a fresh sample from its current law with
probability $\theta$. Accept each proposal disjoint from all others, using any realizing
tuple, and set conflicting blocks aside. Remove all proposing blocks and all
touched slots. At load at most one each slot survives with probability
$s_v\ge1-\theta\sum_i n_i\mu_i(v)\ge\rho$ by the union bound. Independently retain each surviving slot $v$ with
probability $\rho/s_v$, determined before the round. Let $R$ be the set of retained slots. For the next round condition
each law on using only slots in $R$.

Condition on the history before the round. Suppose the one- and two-slot probabilities are
$O(1/p)$ and $O(1/p^2)$. Any $k\le5$ distinct slots available at the start of the round belong to $R$ jointly
with probability $\rho^k+O(1/p)$. Indeed, for their set $D$ a block of
type $i$ misses $D$ with probability
\[
 1-\theta\sum_{v\in D}\mu_i(v)+O(p^{-2})
 =\prod_{v\in D}(1-\theta\mu_i(v))+O(p^{-2}).
\]
Multiplying over $O(p)$ blocks gives $\prod_{v\in D}s_v+O(1/p)$,
and thinning gives the assertion.

In the following masses $E$ is an independent sample from the
pre-round law $\mu_i$, with $R$ held fixed. Counting only nonproposers
in $n_i^{\rm new}$, we have simultaneously with high probability
\begin{align*}
 \mu_i(E\subseteq R)&=\rho^{k_i}+o(1),&
 n_i^{\rm new}&=\rho n_i+o(p),\\
 \mu_i(v\in E,\ E\setminus\{v\}\subseteq R)
    &=\rho^{k_i-1}\mu_i(v)+o(1/p) &&\text{for all }i,v .
\end{align*}
The joint retention estimate gives the stated expectations for the two
masses by summing over $E$. The expected number of remaining blocks
of type $i$ is $\rho n_i$. Changing one proposal or thinning coin
alters at most ten slots of $R$, hence the first mass by $O(1/p)$.
The second ignores retention of $v$ itself, so each altered slot
$w\ne v$ costs at most $\mu_i(v,w)=O(p^{-2})$, the probability of
using both slots. McDiarmid's inequality~\cite{McD} with $O(p)$ inputs gives
simultaneous concentration by a union bound over $O(p)$ choices
(use deviations $p^{-1/4},p^{-5/4}$ for the masses and $p^{3/4}$ for the counts). For $v\in R$, dividing the second mass
by the first gives $\mu_i^{\rm new}(v)=\mu_i(v)/\rho+o(1/p)$.
Multiplying by $n_i^{\rm new}$ and summing over the boundedly many
types shows that loads change by $o(1)$ uniformly.
The two-slot bound persists since the conditioning event has probability
bounded away from zero. Over any fixed number of rounds the total load
increase at each surviving slot is $o(1)<\alpha/2$, closing the induction.

Conditional on a proposal, its conflict probability is at most
$5\theta$ by the load bound. Thus the expected number of conflicting proposals is at most
$5\theta^2\sum_i n_i$. By Markov's inequality, with probability at least
$1/2$ there are at most $10\theta^2\sum_i n_i$ such proposals. We can
therefore meet this bound together with the concentration estimates. After $r$ rounds the exceptions,
including nonparticipants, number at most
$(10\theta+\rho^r)bp+o(p)$, since initially there are at most $bp$
blocks and $\sum_{j\ge0}\rho^j=1/\theta$. Choose $\theta$ small and
then $r$ large so that $b(10\theta+\rho^r)<\eta/100$. Thus for all
large $p$ fewer than $\eta p/100$ blocks remain. Fill these blocks
greedily with the original zero-sum law on the reserved interval.
The chance of an internal repetition is $O(1/(\eta p))$, and the
chance of hitting a previously used reserved slot is at most five
times $5\eta p/100$ divided by the interval size. Their sum is below one.
\end{proof}

Suppose now $d$ is fixed and $h\ge\gamma n$ for a constant $0<\gamma\le1$.
For $q_v=\min(d_v,d+1)$ and $\eta=\gamma/(4(d+1))$,
$\sum_v1/q_v=x-h/[d(d+1)]\le(1-4\eta)x$.
Fix an integer $L>12/\eta$ and take the odd integer $p=2m+1$ nearest to $(1-\eta)x/L$.
Start with weights $p(\lceil K/p\rceil+6+W_e)$. For a vertex $v$,
divide its sum by $p$ and reduce modulo $(d+2)L$. Write the residue
as $iL+j$, $0\le j<L$. This puts $v$ in cell $(i,j)$.

Use the star construction of Section~\ref{sec:table} on a minimal
edge cover of $G$, splitting off a pair at a center only while
it has more than $d+2$ leaves, so a split center retains $d+1$ or
$d+2$ leaves. Take as many primary incidences as possible up
to $d+1$, including all pendants. Leaves and unsplit centers have
$d_v-1$ trial incidences and split centers have at least $d$ pendants.
Now omit edges with two extra incidences and set $W_e=0$ there.
This leaves all primary counts unchanged.

Independently of the trial, choose each group parameter uniformly in
$[0,L)$, with the choices mutually independent.
At a center the column is a fixed translate of $u$ modulo $L$.
At a leaf it is a fixed translate of the star weight, which is
uniform modulo $L$ by Section~\ref{sec:table}. Given the extra count
and either $u$ at a center or the star weight at a leaf, the primary
rank is still uniform. Indeed, $u$ is independent of the trial, and at a leaf the
deleted star edge leaves the center variable and its pendant variables
independent of all trials at that leaf.
The rank has at least $q_v$ and at most $d+2$ possible values,
all giving different rows. Thus $v$ lies in any specified cell with
probability at most $1/(Lq_v)$, and each cell has
expected size at most $(1-4\eta)x/L$. Only $O_d(n)$ independent
variables occur since each trial edge has a primary end, and changing
one affects $O_d(1)$ sums since split pairs have constant total.
Since $(1-2\eta)p-(1-4\eta)x/L=\Omega(n)$ and $(d+2)L$ is fixed,
McDiarmid's inequality gives an outcome with all loads below $(1-2\eta)p$.

Root a spanning tree in each component. Divide its preorder into
consecutive blocks of sizes $3,4,5$, possible for every order at least three.
Apply Lemma~\ref{lem:blocks} with $b=(d+2)L$, $\alpha=2\eta$ and alternating tree
signs. Prescribe changes $\eps_v y_v$. On each block $D$ their
signed sum is $\sum_{v\in D}\eps_v^2y_v=0$. Each subtree is an interval,
cutting at most two blocks, so \eqref{eq:tree} costs at most $10m<5p$
on each edge. Equal sums are separated within cells and distinct sums
had gaps at least $p$. Since $0\le W_e\le L$ the weights belong to
$(K,K+p(L+12)]\subseteq(K,K+x]$ for large $n$.

\section{Regular components of fixed degree}\label{sec:regular}
Fix $d\ge2$. We first apply the grid construction of
Sections~\ref{sec:many} and~\ref{sec:pairs} directly to regular graphs.
There is a constant $C_d\ge0$ such that $s(G)\le n/d+C_d$ for every
$d$-regular graph with at most $16d$ components. Indeed, otherwise a
sequence with $s(G)-n/d\to\infty$ would give, on passing to a subsequence,
$n\to\infty$, $h=0$, $P=G$, and $e_P(B)=nd/2$.

Suppose now that $G$ has more than $16d$ components. Divide the $16d$
largest components into two collections of $8d$ components each. Let
$n_i$ be the total order of the $i$th collection and weight it irregularly
with weights at most $K_i=\lceil n_i/d+C_d\rceil$. Put
$m=n-n_1-n_2$ and $K=K_1+K_2+\lceil m/d\rceil$. Replace each weight
$w$ in the second collection by $K+1-w$. The sums in the first collection
are at most $dK_1$ and those in the second are at least
$d(K+1-K_2)\ge dK_1+m+d$.

Partition the first $m$ integers of $[dK_1+1,dK_1+m+1]$ into consecutive
blocks of the orders of the remaining components. Process these blocks
from left to right. Whenever the current block sum is odd, interchange
its last entry and the next integer, using the spare integer at the end
if necessary. All block sums are now even. Relative to the original block,
only the first and last entries may have changed, by $-1$ and $+1$,
respectively.

Consider a component of order $a$ and let $b$ be the midpoint of its
original block. Pair the vertices of each tree sign as in
Section~\ref{sec:table}. Assign symmetric entries about $b$ to the pairs
and the central entries to the unpaired vertices. Then make the indicated
changes at the ends. If the component is bipartite, the two sign classes
have equal size by regularity. The extreme entries form a pair of one
sign, so their changes contribute at most one in absolute value to the
signed total. If the class sizes are even, there are no unpaired vertices.
Otherwise the two unpaired vertices have opposite signs, so their consecutive
central entries contribute $1$ or $-1$ according to their order. Choose this
order, when needed, so that the absolute signed total is at most one.
It is therefore zero by parity.

Round constant edge weights $b/d$ by Lemma~\ref{lem:round}. Let the
residual at a vertex be its assigned entry minus its current weighted
degree. On any subtree the absolute signed sum of the residuals is at
most $3a$. Indeed, relative to $b$, the two possible cut pairs contribute
at most $a-1$, central entries and end changes at most three, and rounding
at most $a$. The signed sum $Z$ over the component is even, since edges
count twice modulo two, and it is zero in the bipartite case. Otherwise
some edge off the tree has both ends of the same sign $\eps$. Add
$\eps Z/2$ to its weight. This cancels $Z$ and changes the signed sum
on any subtree by at most $|Z|\le3a$. Now \eqref{eq:tree} requires
corrections of at most $6a$ on tree edges.

Thus every weight is within $6a+1$ of $b/d$. Since $K_1<b/d<K-K_2$
and both collections contain $8d$ components of orders at least $a$,
$K_i\ge8a$ and all weights lie in $[1,K]$. Thus the regular components together need weights at most
$n/d+2C_d+3$.

\paragraph*{Completion of the proof of Theorem~\ref{thm:main}.}
Let $G_0$ denote the original graph of order $N$ in
Section~\ref{sec:table}. For fixed $d$, the $d$-regular components
removed from $G_0$ have an irregular weighting with maximum weight
$K\le (N-n)/d+O_d(1)$. Their weighted degrees are all at most $dK$.
For $d\to\infty$ we have $n=N$ and $K=0$.

If $n\to\infty$, one of the constructions in
Sections~\ref{sec:pairs}, \ref{sec:few} and~\ref{sec:slack} gives the
remaining $n$ vertices distinct weighted degrees greater than $dK$.
For bounded $n$ the same follows from Section~\ref{sec:table}.
Combining the weightings gives
\[
 s(G_0)\le K+n/d+O(1)\le N/d+O(1).
\]
For $d\to\infty$ the constants are absolute. For fixed $d$ a bound on
the chosen subsequence suffices. In particular, Section~\ref{sec:slack}
gives the bound $K+x$ uniformly in $K$ once $n$ is sufficiently large
in terms of $d$ and $\gamma$. In either case this contradicts
$s(G_0)-N/d\to\infty$ and proves Theorem~\ref{thm:main}.
\hfill$\square$

\section{Sharp bounds for special classes and three conjectures}\label{sec:sharp}
\subsection{Two consequences of the interval construction}
In both applications we take $P$ to be an edge-minimal spanning
subgraph of minimum degree at least $d$, as in Section~\ref{sec:table}.

Let $G$ be a simple graph of order $n$ with a partition $V(G)=U\sqcup Y$.
Suppose that each vertex of $U$ has degree $d\ge2$ and at least $0.9d$
neighbors in $Y$, and each vertex of $Y$ has at least $100d$ neighbors
in $U$. Then
\[
                   s(G)=1+\lceil(|U|-1)/d\rceil .
\]
Indeed $100|Y|\le |U|$ by counting edges between the two sets and
$d\le n/100$. Since every edge incident with $U$ survives in $P$,
\eqref{eq:single} applies with $Z=\varnothing$. Conversely, weights
at most $k$ give at most $d(k-1)+1$ different sums on $U$.

Let $G$ be a simple graph of order $n$ and minimum degree $d\ge1$
with no isolated edge. Put
$\rho=10^{-5}$. If some set $S$ of at most $\rho n$ vertices
meets all but at most $\rho nd$ edges of $G$, then
\[
                        s(G)\le\lceil n/d\rceil+1.
\]
For $d=1$ use Nierhoff's bound~\cite{N} ($n=3$ is immediate).
Otherwise put $W=V(G)\setminus S$. Each
vertex of $W$ with degree greater than $n/100$ has more than
$n/100-|S|$ neighbors in $W$. There are at most
$2\rho nd/(n/100-|S|)\le201\rho n$ such vertices. Section~\ref{sec:few}
gives $|Y|+|Z|\le1222\rho n<n/80$, so \eqref{eq:single} applies.

This bound on $s(G)$ is sharp. Let $n=d^3$ and $d\ge10^5$, and join a cycle of order
$n-d+2$ to an independent set $S$ of order $d-2$. The two size conditions
hold and counting sums on the cycle gives
$s(G)\ge1+\lceil(n-d+1)/d\rceil=d^2+1$.

\subsection{Joins with a regular graph}\label{sec:joins}
The \emph{join} $F\vee H$ is obtained from the disjoint union of $F$ and
$H$ by adding all edges between them. When both parts are edgeless the
graph is complete bipartite. For this case see Faudree et al.~\cite{FSJL}.
\begin{theorem}\label{thm:join}
Let $F\vee H$ be the join of an $r$-regular graph $F$ of order $m$
and a graph $H$ of order $h$.
If $h\ge r$, $d=h+r\ge2$ and $m\ge2d+2$, then
\[
                 s(F\vee H)=1+\lceil(m-1)/d\rceil .
\]
\end{theorem}
\begin{proof}
The vertices of $F$ have degree $d$ in the join, giving the lower
bound. Put $L=\lceil(m-1)/d\rceil\ge3$. We start with weight one and
use additions in $[0,L]$, zero on the edges within $H$.
Partition $V(F)$ into sets $X,Z$ of sizes $\lceil m/2\rceil,\lfloor m/2\rfloor$
so as to minimize the number of crossing edges. If $a,b$ are the maximum
crossing degrees on the two sides, then $a+b\le r+1$, with equality
only if every vertex attaining one maximum is adjacent to every vertex
attaining the other. Indeed, interchanging two such vertices $x,z$ changes
the size of the cut by $2(r-a-b+\ind_{\{xz\in E(F)\}})$.

Put $P=\lceil(dL+1)/2\rceil$, $Q=\lfloor(dL+1)/2\rfloor$.
Prescribe total additions $k$ on $X$ for $P-|X|\le k<P$ and $dL-k$
on $Z$ for $Q-|Z|\le k<Q$. These totals are distinct and both starts
lie in $[0,d/2]$ since $0\le dL+1-m<d$.
As in Section~\ref{sec:few}, assign in increasing $k$, breaking ties
arbitrarily. Each edge of $F$ takes $0$ or $L$ according as its first
end lies in $X$ or $Z$. Require at most $q=\lfloor k/L\rfloor$ earlier
crossing neighbors at each step.

Consider a step on either side. Write $R=P$ or $Q$ for the corresponding
upper endpoint, and $a,b$ for the maximum crossing degrees on this side
and the other, respectively. There are $R-k$ vertices left on this side.
If $q\ge a$ any one will do. Otherwise at most $b(k+1)/(q+1)\le bL$ are
forbidden, since at most $k+1$ vertices have been chosen on the other side.
But $R-k\ge rL-k\ge(r-q-1)L+1$. Thus failure requires $a+b=r+1$ and
$q=a-1$. Only vertices of maximum crossing degree can now be forbidden,
and there are at most $b$ of them by the adjacency condition. Since at
least $(b-1)L+1$ vertices remain, failure forces $b=1$, $a=r$ and
$1\ge R-k\ge R-rL+1$. Hence $R=rL$, $d=2r$ and the side is $Z$.

In this case $P=rL+1$. Every vertex of $X$ incident with a crossing edge has
crossing degree one and must be adjacent to every vertex of crossing
degree $r$ in $Z$. Hence the cut is a star. Restart by giving its
center the first position in $Z$ and its $r$ leaves the last $r$
positions in $X$. The center comes first since $Q-|Z|\le P-|X|$
and $|X|>r$. Each leaf has $k\ge P-r\ge L$, since $L\ge3$.
The other positions can be filled arbitrarily.

Let $z_v$ count the earlier crossing neighbors of $v$ and put
$t_v=k-z_vL$ for its assigned position $k$. The remaining demand $s_v$
on the edges to $H$ is $t_v$ on $X$ and $hL-t_v$ on $Z$. Both are in
$[0,hL]$ since $0\le t_v\le k\le dL/2\le hL$.
Also $\max_X z_v+\max_Z z_v\le r$, since otherwise two adjacent
maximizers would each have to precede the other.

Put $w_v=\min(s_v,hL-s_v)=\min(t_v,hL-t_v)$. For each $1\le i\le h$,
the position $k=Q-i$ occurs on both sides since $Q-h\ge d/2$.
Note that $dL\le 2Q$ and $Q\le hL$.
If either of the two minima is attained at $hL-t_v$, it is at least
$hL-k\ge i$. Otherwise the two values sum to at least
$2k-rL\ge hL-2i\ge i$, since $L\ge3$. Thus $W=\sum_v w_v\ge h(h+1)/2$.

Complementing additions on $F$ in $[0,L]$ and demands in $[0,hL]$
preserves the margins and reflects the totals. Thus we may assume
$A=\sum_v s_v\ge mhL/2$. Order $H$ by increasing internal
degree, allowing ties. Write $A-\binom h2=hu+t$, $0\le t<h$.
Adding one to the last $t$ terms of $u,\ldots,u+h-1$ gives strictly
increasing column totals $b_j$ summing to $A$ with
$|b_j-A/h|\le(h+1)/2$.
On the edge from $v$ to the $j$th vertex of $H$ use the addition
$s_v/h+(w_v/W)(b_j-A/h)$. These additions have row sums $s_v$ and
column sums $b_j$, and lie in $[0,L]$ since the second term has absolute
value at most $w_v/h$. Apply Lemma~\ref{lem:round} to the bipartite
graph of joining edges alone, preserving the integer sums on both sides. The sums on $H$ increase strictly from at least
$m+mL/2-(h+1)/2>d+dL$ since $m\ge2d+2$.
\end{proof}
\Needspace{13\baselineskip}
\subsection{Disjoint triangles and a four-cycle}
Faudree et al.~\cite{FSJL} determined $s(tK_3)$ for the
disjoint union of $t$ triangles. We show that the same number of weights
suffices for any common list of real numbers.

\begin{theorem}\label{thm:triangles}
For an integer $t\ge1$, let $tK_3$ denote the disjoint union of $t$
triangles. Let $k(t)$ be the least positive integer $k$ such that for every
set $S$ of $k$ real numbers, $tK_3$ admits an irregular weighting
with weights in $S$. Then
\[
 k(t)=s(tK_3)=\left\lceil\frac{3t+3}{2}\right\rceil+
                 \ind_{\{t\equiv3\pmod4\}}.
\]
\end{theorem}
\begin{proof}
Clearly $k(t)\ge s(tK_3)$. In an irregular weighting with weights
in $\{1,\ldots,k\}$ the three edges of each triangle have distinct
weights. Thus all $3t$ sums lie in $[3,2k-1]$, so $3t\le2k-3$.
If $t=4j+3$ and $k=6j+6$, all integers in this interval must occur.
Their sum is $3t(k+1)$, which is odd, whereas each edge weight
is counted twice.

For the upper bound, first take eight numbers $x_0<\cdots<x_7$ and write $ijk$ for a
triangle with weights $x_i,x_j,x_k$. Put $g_i=x_{i+1}-x_i$.
We can weight four triangles with all twelve sums distinct and
greater than $x_0+x_1$. For each choice in the first column,
the last two columns give the only possible equalities of sums.
\[
\begin{array}{c@{\qquad}ll}
 023,\ 134,\ 245,\ 467 & g_1=g_3 & g_2=g_4\\
 023,\ 134,\ 246,\ 567 & g_1=g_3 & g_2=g_4+g_5\\
 023,\ 135,\ 245,\ 467 & g_1=g_3+g_4 & g_1=g_4\\
 023,\ 135,\ 346,\ 567 & g_1=g_3+g_4 & g_1+g_2=g_4
\end{array}
\]
To check the table, two sums indexed by distinct pairs $ij,kl$ with
$i<j$ and $k<l$ can agree only if, up to order, $i<k<l<j$.
In the first row the only such pairs are $14,23$ and $25,34$.
They give $x_1+x_4=x_2+x_3$ and $x_2+x_5=x_3+x_4$, respectively.
If $g_1\ne g_3$, the first two rows cannot both fail, since $g_5>0$.
If $g_1=g_3$, the first equality in each of the last two rows is
impossible, and the other two equalities are incompatible since $g_2>0$.

Write $t=4q+r$, $0\le r<4$. In the increasing list use the first
$r$ of $012,234,456$, taking $2r+1$ entries if $r>0$. The three sums in each of these triangles
are smaller than the three in the next one. If $r=0$,
start with two unused entries. For each of the $q$ groups of four
triangles take the last two entries so far and the next six entries.
All earlier sums are at most the sum of the two repeated entries.
The table thus gives the required weighting with
$6q+\max(2,2r+1)$ entries, which is the asserted number.
\end{proof}

For $n=3t$, Theorem~\ref{thm:triangles} gives
$s(tK_3)=\lceil n/2\rceil+2$ whenever $t\not\equiv1\pmod4$.
For $t\equiv3\pmod4$ this is $n/2+5/2$. In particular, $s(3K_3)=7$,
so the constant $C$ in Theorem~\ref{thm:main} must be at least $5/2$.

For the disjoint union $G=C_4\sqcup(4j+2)K_3$, $j=0,1,\ldots$, we have
$n=12j+10$ and $s(G)=n/2+2$. With weights in $\{1,\ldots,n/2+1\}$,
distinct sums would omit one of $2,\ldots,n+2$, necessarily odd since
$n\equiv2\pmod4$ and the sums have even total. Each triangle needs
three distinct weights. Hence both extremes occur at opposite vertices
of the $4$-cycle, forcing equal sums at the other two. Conversely, take
any common list $x_1<\cdots<x_k$, where $k=n/2+2$. Use
$x_1,x_1,x_2,x_3$ in cyclic order on $C_4$. Its sums are
$2x_1<x_1+x_2<x_1+x_3<x_2+x_3$. The $k-2=6j+5$ entries
$x_3,\ldots,x_k$ suffice for the triangles by Theorem~\ref{thm:triangles},
and their sums are at least $x_3+x_4>x_2+x_3$.

\Needspace{11\baselineskip}
\subsection{List irregularity strength}
In Theorem~\ref{thm:triangles} all edges have the same list. What happens
if each edge has its own list? For list versions of irregularity strength,
see Seamone and Stevens~\cite{SS}.

Let $G$ have minimum degree $\delta\ge1$ and no isolated edge.
Let $s_{\ell}(G)$ be the least positive integer $k$ such that every
assignment of a list $L_e$ of $k$ distinct real numbers to each edge $e$
admits an irregular weighting $w$ with $w(e)\in L_e$ for all $e$.
Let $s_{\ell}^{*}(G)$ be the least positive integer $k$ such that for
every such list assignment and every $f:V(G)\to\mathbb R$ one can choose
$w(e)\in L_e$ so that the sums $f(v)+\sigma_w(v)$ are pairwise distinct.
For each pair of vertices some edge is incident with exactly one of them,
so at most a fraction $1/k$ of all choices give the pair equal sums.
Thus $k>\binom n2$ suffices for every $f$. Considering the common list
$\{1,\ldots,k\}$ and the case $f=0$ gives
\[
 s(G)\le s_{\ell}(G)\le s_{\ell}^{*}(G).
\]

\Needspace{12\baselineskip}
Consider $K_{m,m}$ with $m\ge2$. Here $\delta=n/2$ and $\lceil n/\delta\rceil+1=3$.
The sum of the weighted degrees on either side is $\sum_e w(e)$,
so prescribed vertex weights cannot always be absorbed into the edge weights.

For odd $m\ge3$, Chartrand et al.~\cite{Char} proved $s(K_{m,m})\le4$
and Gy\'arf\'as~\cite{Gyarfas} proved equality. For the lower bound,
subtract one from each weight in $\{1,2,3\}$. If the sums were distinct,
the largest $m$ would exceed the smallest $m$ in total by at least $m^2$.
Edges between the groups cancel, and the group with larger sums spans at most
$\lfloor m^2/4\rfloor$ edges. Thus the difference is at most
$4\lfloor m^2/4\rfloor<m^2$.

For even $m$, Chartrand et al.~\cite{Char} proved $s(K_{m,m})=3$. We give a list version.

\begin{proposition}\label{prop:balanced}
Let $m\ge2$ be even and let $M$ be any perfect matching of $K_{m,m}$.
Give each edge $e$ a list $L_e$ of two distinct real numbers if $e\in M$
and three distinct real numbers otherwise. For every $f:V(K_{m,m})\to\mathbb R$
one can choose $w(e)\in L_e$ so that the $2m$ sums $f(v)+\sigma_w(v)$
are pairwise distinct.
\end{proposition}

\begin{proof}
Label the parts $u_1,\ldots,u_m$ and $v_1,\ldots,v_m$ so that
$M=\{u_iv_i:1\le i\le m\}$. Write $w_{ij}=w(u_iv_j)$ and let $B$ be the
unsigned incidence matrix in this vertex order. For a tuple $z$ put
$\Delta(z)=\prod_{r<s}(z_s-z_r)$ and set $P(w)=\Delta(f+Bw)$.
We seek a point in $\prod_e L_e$ at which $P$ is nonzero.
Put $t_e=|L_e|-1$, so $t_{ii}=1$ and $t_{ij}=2$ for $i\ne j$.
We claim that the coefficient of $w^t=\prod_{i,j}w_{ij}^{t_{ij}}$ is
\[
 [w^t]P=\frac{\prod_{r=0}^{2m-1}r!}{2^{m(m-1)}}\,m!\binom{m}{m/2}.
\]

Write $z=(x_1,\ldots,x_m,y_1,\ldots,y_m)$ and
$R(z)=\prod_{i,j}(x_i+y_j)^{t_{ij}}$. Differentiation with respect
to $w_{ij}$ acts on $\Delta$ as $\partial_{x_i}+\partial_{y_j}$.
Since $\sum_{i,j}t_{ij}=\binom{2m}{2}=\deg\Delta$, the chain rule gives
\[
 2^{m(m-1)}[w^t]P=\Big(\prod_{i,j}t_{ij}!\Big)[w^t]P
 =R(\partial_z)\Delta(z),
\]
independently of $f$.
For distinct coordinates of $z$, write $z_\pi=(z_{\pi(1)},\ldots,z_{\pi(2m)})$.
Then
\[
 \frac{R(\partial_z)\Delta(z)}{\prod_{r=0}^{2m-1}r!}
   =\sum_{\pi\in S_{2m}}\frac{R(z_\pi)}{\Delta(z_\pi)}.
\]
By linearity it suffices to check this for a monomial of degree $\binom{2m}{2}$.
If two exponents coincide, both sides vanish by alternation. Otherwise
the exponents permute $0,\ldots,2m-1$. Expanding the Vandermonde
determinant $\Delta(z)=\det[z_i^{j-1}]$ gives the sign of this
permutation on both sides.

Fix the ordered $x$-coordinates and sum over all orders of the remaining
coordinates. Factoring out $\prod_{i,j}(x_i+y_j)$ from $R$ leaves
$\prod_i\prod_{h\ne i}(x_i+y_h)$. Since $\Delta(y_\tau)$ contributes
the sign of $\tau$, expansion of the determinant gives
\[
 \sum_{\tau\in S_m}\frac{R(x,y_\tau)}{\Delta(x,y_\tau)}
 =
 \frac{\det\!\left[\prod_{h\ne j}(x_i+y_h)\right]_{i,j=1}^m}
      {\Delta(x)\Delta(y)}
 \prod_{i,j}\frac{x_i+y_j}{y_j-x_i}
 =\prod_{i,j}\frac{x_i+y_j}{y_j-x_i}.
\]
For the last equality, the determinant is alternating in each part
and hence divisible by $\Delta(x)\Delta(y)$, which has the same degree.
Setting $y_i=-x_i$ makes the matrix diagonal, and both the determinant
and $\Delta(x)\Delta(y)$ become $(-1)^{\binom m2}\Delta(x)^2$.

Now take the $2m$ numbers $\pm1,\ldots,\pm m$. If an opposite pair is
split between the parts, the product vanishes. Otherwise, for each $y_j$,
the two factors corresponding to $a,-a$ in the first part multiply to one.
There are $\binom{m}{m/2}$ ways to choose the pairs in the first part
and $m!$ ways to order its entries. This proves the coefficient formula.

Finally, reduce $P$ in each $w_e$ modulo $\prod_{a\in L_e}(w_e-a)$.
This preserves its values on $\prod_e L_e$. Since $\deg P\le\sum_e t_e$
and $t_e=|L_e|-1$, the monomial $w^t$ is unchanged and every monomial
affected by reduction drops below the degree of $w^t$. The remainder is nonzero
and has degree less than $|L_e|$ in each $w_e$. By successive univariate
interpolation it cannot vanish on $\prod_e L_e$.
\end{proof}

It follows that for every even $m\ge2$,
\[
 s(K_{m,m})=s_{\ell}(K_{m,m})=s_{\ell}^{*}(K_{m,m})=3.
\]
For the upper bound, discard one entry on each edge of a perfect matching
and apply Proposition~\ref{prop:balanced}. The common list $\{1,2\}$ with
$f=0$ gives at most $m+1<2m$ distinct sums.

\Needspace{16\baselineskip}
\subsection{Three conjectures}
For which graphs does at least one of these three parameters exceed
$\lceil n/\delta\rceil+1$?\par
Baril, Kheddouci and Togni~\cite{BKT} noted that the connected
$d$-regular graphs whose irregularity strength was then known all satisfied
$s(G)\le\lceil(n-1)/d\rceil+2$. Przyby{\l}o~\cite[Theorem~7]{Dense} proved in particular that
$s(G)\le3$ for $\delta\ge(1/2+\varepsilon)n$ and $n$ sufficiently large
in terms of $\varepsilon>0$.

For $\delta\ge n/2$ the proposed bound is $3$. By the list 1-2-3 theorem,
lists of three real numbers suffice to distinguish adjacent vertices in a
graph without isolated edges, even with prescribed vertex weights. For this
theorem and related results on permanents, see~\cite{Claude,Davis,KK,WY}.
In this range of $\delta$, our last conjecture asks for distinct sums at
all vertices, subject to the exclusions below.

If $G$ is connected and non-bipartite, then $s_{\ell}^{*}(G)=s_{\ell}(G)$.
Indeed, let $B$ be the unsigned vertex-edge incidence matrix of $G$.
If $B^{\mathsf T}z=0$, then $z_u=-z_v$ on every edge $uv$. It follows
that $z$ vanishes on an odd cycle and hence on all of $G$ by connectivity.
Thus $B$ has full row rank over $\mathbb R$. Given $f$, choose
$a\in\mathbb R^{E(G)}$ with $Ba=f$. For lists $L_e$ of size $s_{\ell}(G)$,
choose an irregular weighting $w'$ from the translated lists $L_e+a_e$.
Putting $w(e)=w'(e)-a_e$ gives $w(e)\in L_e$ and
\[
 f(v)+\sigma_w(v)=f(v)+\sigma_{w'}(v)-(Ba)_v=\sigma_{w'}(v)
 \qquad (v\in V(G)).
\]
Since $f$ was arbitrary, this proves $s_{\ell}^{*}(G)\le s_{\ell}(G)$.

Suppose $\delta\ge n/2$ and $G$ has no isolated edge. Each component has
at least $\delta+1$ vertices, so $G$ is connected. If $G$ is bipartite,
each part has at least $n/2$ vertices, forcing $G\cong K_{m,m}$ with
$m=\delta=n/2\ge2$. For even $m$,
Proposition~\ref{prop:balanced} gives $s_{\ell}^{*}(G)=s_{\ell}(G)=3$.
Thus the two list conjectures are equivalent for $\delta\ge n/2$
once we exclude $K_{m,m}$ with odd $m$.

Let $\mathcal E$ be the family of graphs isomorphic to one of the following.
\par\noindent\textup{(1)}\enspace $tK_3$ ($t\ge1$, $t\not\equiv1\pmod4$),
\par\noindent\textup{(2)}\enspace $C_4\sqcup(4j+2)K_3$ ($j=0,1,\ldots$),
\par\noindent\textup{(3)}\enspace $K_{m,m}$ ($m\ge3$ odd).

The preceding two subsections give $s(G)=\lceil n/\delta\rceil+2$ for
every $G\in\mathcal E$. We conjecture that $\lceil n/\delta\rceil+1$
suffices for all three parameters outside $\mathcal E$. The graphs
$K_{m,m}$ with even $m\ge2$ show that each bound would be sharp.

\begin{conjecture}\label{conj:ord}
Let $G$ be a simple graph of order $n$ with no isolated edge
and minimum~degree~$\delta\ge1$. If $G\notin\mathcal E$, then
\[
 \makebox[2.6em][r]{$s(G)$}\le\left\lceil\frac{n}{\delta}\right\rceil+1.
\]
\end{conjecture}
\begin{conjecture}\label{conj:list}
Let $G$ be a simple graph of order $n$ with no isolated edge
and minimum~degree~$\delta\ge1$. If $G\notin\mathcal E$, then
\[
 \makebox[2.6em][r]{$s_{\ell}(G)$}\le\left\lceil\frac{n}{\delta}\right\rceil+1.
\]
\end{conjecture}
\begin{conjecture}\label{conj:weighted}
Let $G$ be a simple graph of order $n$ with no isolated edge
and minimum~degree~$\delta\ge1$. If $G\notin\mathcal E$, then
\[
 \makebox[2.6em][r]{$s_{\ell}^{*}(G)$}\le\left\lceil\frac{n}{\delta}\right\rceil+1.
\]
\end{conjecture}

\section*{Declarations}
\noindent\textbf{Conflict of interest.} The author declares that he has no conflict of interest.

\smallskip
\noindent\textbf{Data availability.} No datasets were generated or analysed in this study.

\smallskip
\noindent\textbf{Funding.} This work was supported in part by the Natural Science Foundation of Fujian Province
(No.~2026J001751), the Fundamental Research Funds for the Central Universities (No.~ZQN-904)
and the National Natural Science Foundation of China (No.~11701195).

\section*{Declaration of generative AI use}
The author used ChatGPT (OpenAI) to explore approaches to the proof, check arguments and
revise the English. The author takes responsibility for the content of the paper.

\end{document}